\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor,booktabs}
\usepackage{enumitem,needspace,hyperref,bookmark}
\definecolor{inklink}{RGB}{27,72,108}
\hypersetup{colorlinks=true,allcolors=inklink,bookmarksnumbered=true,bookmarksdepth=2,
  pdftitle={Pseudocyclicity of equivalenced coherent configurations},
  pdfsubject={Ponomarenko's conjecture on rank and valency},
  pdfkeywords={coherent configurations, association schemes, pseudocyclic schemes,
  Frobenius groups, schurity, separability, graph isomorphism, Weisfeiler-Leman algorithm}}
\setlist{itemsep=2pt,topsep=5pt}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 1pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{example}[theorem]{Example}
\newtheorem{proposition}[theorem]{Proposition}
\AddToHook{env/example/before}{\Needspace{5\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{5\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{5\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proof/before}{\Needspace{2\baselineskip}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Var}{Var}
\newcommand{\one}{\mathbf{1}}
\newcommand{\EE}{\mathbb E}
\newcommand{\al}{\mathcal A}
\newcommand{\com}{\mathcal D}
\newcommand{\op}{\mathrm{op}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\title{Pseudocyclicity of equivalenced coherent configurations}
\author{Radu Curticapean}
\hypersetup{pdfauthor={Radu Curticapean}}
\date{}
\begin{document}
\begin{center}
{\LARGE \csname @title\endcsname\par}
\medskip
Contributed by \csname @author\endcsname, with no claim of authorship
\end{center}

\begin{abstract}
We prove Ponomarenko's Conjecture~5.4. Fix $c>1$. A homogeneous
coherent configuration on $n$ points with common off-diagonal valency
$k$ and rank $s>ck^2$ is pseudocyclic, schurian and separable for
sufficiently large $n$. Each isomorphism of intersection tables lifts
to exactly $nk$ point bijections, listable in deterministic polynomial
time. An explicit sufficient bound is $n\ge 2^{20}k^3$. The proof uses
a tensor on three copies of the point set to count incompatible
assignments. We determine which degrees admit equivalenced schemes in
this range. Graphs with such stable pair colorings are identified by
two-dimensional Weisfeiler--Leman. Every commutative imprimitive
equivalenced scheme is pseudocyclic without a size bound.
\end{abstract}

\section{Equal valencies and agreement counts}\label{sec:intro}

Color the ordered pairs of a finite set $\Omega$ of $n>1$ points.
Reserve one color for the diagonal. Suppose each off-diagonal color
occurs exactly $k$ times in every row.
Two distinct columns then agree in $k-1$ rows on average, by counting
ordered pairs of equal colors one row at a time. When must the number of
agreements be the same for \emph{every} pair of distinct columns?

We require the coloring $r$ to be a homogeneous coherent configuration,
also called an association scheme or simply a scheme. The diagonal is
one color $0$, reversal of a pair takes each color $i$ to a fixed color
$i^*$, and the number of paths from $x$ to $y$ with successive colors
$i,j$ depends only on $t=r(x,y)$. Write $p_{ij}^t$ for this intersection
number. The zero-one color matrices satisfy
\[
  B_0=I,\qquad B_i^T=B_{i^*},\qquad \sum_i B_i=J,\qquad
  B_iB_j=\sum_t p_{ij}^t B_t.
\]
Here $J$ is the all-ones matrix. The $B_i$ need not commute.
These counting rules hold, for example, for the stable pair coloring of
two-dimensional Weisfeiler--Leman (2-WL) if the diagonal stays one color.
A scheme with the stated equal valencies is \emph{equivalenced}.
Write $v_0=1$, $v_i=k$ for $i\ne0$. These are both the row and
the column sums. The rank $s$ is the number of colors, so $n=1+k(s-1)$.

A scheme is \emph{pseudocyclic} if for every nonprincipal simple module
of its complex adjacency algebra the ratio of its multiplicity in
$\C^\Omega$ to its dimension is the same. The principal module consists of
the constant vectors. By Muzychuk and Ponomarenko~\cite[Theorem~2.2]{MP},
pseudocyclicity is equivalent to equal off-diagonal valencies $k$ and
exactly $k-1$ agreements for each pair of distinct columns. The common
ratio is then $k$. Ponomarenko~\cite[Conjecture~5.4]{P} asked whether
a rank bound $s>ck^2$ for some absolute $c$ forces this conclusion at
sufficiently large degree $n$.

\begin{theorem}\label{thm:main}
Let a scheme of degree $n$ and rank $s$ be equivalenced of valency $k$.
Each of the following hypotheses suffices for all the conclusions below.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $n\ge 2^{20}k^3$.
\item $n\ge (1+\epsilon)k^3$ for fixed $\epsilon>0$ and $k$ sufficiently
large in terms of $\epsilon$.
\end{enumerate}
The scheme is pseudocyclic, schurian and separable. Its color-preserving
automorphism group has order $nk$ and acts freely on ordered pairs of
distinct points. For $k>1$ it is a Frobenius group.
Every prescribed isomorphism of intersection tables to another scheme is
induced by exactly $nk$ point bijections. Given the two colorings and the
correspondence, all these bijections can be listed in deterministic
polynomial time.
\end{theorem}

Here \emph{schurian} means that the colors are exactly the orbits of the
automorphism group on ordered pairs. An isomorphism of intersection
tables is a bijection of colors preserving all $p_{ij}^t$.
A scheme is \emph{separable} if each such isomorphism is induced by a
bijection of points. Even if one allows arbitrary coherent configurations
as targets, a table isomorphism preserves the algebra identity, the sum of
the diagonal basis matrices. Thus the target again has just one diagonal
color. The coefficients of the identity in $B_iB_j$ then recover the
transpose and the valencies. We always fix the color correspondence
before counting maps.

Fix such a correspondence and prescribe the images of two distinct
points with the correct pair color. Exactly one lift realizes that
choice. Separability gives some lift, schurity moves its image pair to
the desired pair and freeness gives uniqueness. For a graph satisfying
the hypotheses after 2-WL, equal stable colors thus certify an actual
symmetry. Section~\ref{sec:consequences} treats graphs and possible degrees.

\begin{corollary}\label{cor:conjecture}
For every fixed $c>1$ the conclusions of Theorem~\ref{thm:main} hold for
$s>ck^2$ and $n$ sufficiently large in terms of $c$.
\end{corollary}
\begin{proof}
Choose $0<\epsilon<c-1$. Then $1+k(s-1)>(1+\epsilon)k^3$ for large $k$.
Part~\textup{(i)} covers the finitely many smaller valencies for large $n$.
\end{proof}

In particular this answers both Conjecture~5.4 and the restricted
Question~5.5 of~\cite{P}. The explicit rank bound $s>2^{20}k^2$ suffices
at every degree by integrality. The argument leaves open how far one
can reduce these bounds. It gives no assertion at $n/k^3\to1$.

A scheme is \emph{imprimitive} if some equivalence relation other than
equality and the universal relation is a union of colors. In the
commutative case the existence of such blocks provides another way to
force equal multiplicities.

\begin{theorem}\label{thm:blocks}
Every commutative imprimitive equivalenced scheme is pseudocyclic.
\end{theorem}

\begin{example}[Directions in an affine plane]\label{ex:plane}
Color distinct points by the direction of their line in an affine plane
of order $a$. Each direction partitions the $a^2$ points into parallel
lines and has valency $a-1$. For two different directions a path between
given points is determined by intersecting the two prescribed lines.
It exists unless the joining pair lies in one of those directions or is
diagonal. For twice the same direction the number of paths is $a-1$
on the diagonal, $a-2$ in that direction and zero elsewhere.
This gives a commutative imprimitive scheme. The $a-2$ other points
on the joining line are exactly the agreement witnesses.
All planes of the same order have the same table up to renaming
directions. Non-Desarguesian planes give nonschurian examples
\cite[\S3.5, Theorem~3.1]{MP}, so the conclusion of
Theorem~\ref{thm:blocks} cannot in general include schurity.
\end{example}

\subsection{Where the conjecture comes from}\label{sec:prior}

Start with a transitive permutation group $G$ on $\Omega$. Color ordered
pairs by their orbits under $G$. The counting rules follow by moving
one pair to another of the same color. In the row of $x$ the color
classes are the orbits of the point stabilizer $G_x$. Equal valencies
$k>1$ say precisely that these orbits on $\Omega\setminus\{x\}$ all
have size $k$, the condition of $3/2$-transitivity. In a Frobenius
group, $G_x$ is nontrivial and no nonidentity element of $G_x$ fixes
another point. Hence all these orbits have size $|G_x|$.

Ponomarenko~\cite[pp.~7--8]{P} observed in 2017 that the classification
of $3/2$-transitive groups~\cite[Corollary~3]{LPS} forces a Frobenius
group at large degree and rank above a constant times $k^2$.
Its scheme is pseudocyclic~\cite[Theorem~2.1]{MP}. Conjecture~5.4 asks
for the agreement count without assuming a group action.
Theorem~\ref{thm:main} produces the action as well.

\paragraph{Why the average leaves room.}
Consider the Johnson scheme $J(7,2)$, also used in
\cite[Example~3.3]{CP}. Its 21 points are the two-element subsets of
a seven-element set. Color distinct pairs according as they meet or
are disjoint. These are orbits under permutations of the seven elements.
Both valencies are ten. If two sets meet, five two-element sets meet
both in exactly one element and six avoid both. If the two sets are
disjoint, the corresponding counts are four and three. The agreement
counts are therefore 11 and 7, with average 9. Even with a group in
hand, rank three here leaves the counts unequal.

\paragraph{From pseudocyclicity to symmetry.}
Muzychuk and Ponomarenko~\cite[Theorems~1.1 and~1.3]{MP} proved the
Frobenius and reconstruction results for pseudocyclic schemes of
valency $k>1$ with a sufficient rank bound of order $k^4$.
Chen and Ponomarenko~\cite[Theorem~1.3 and Corollary~1.4]{CP}
give schurity, separability and the Frobenius conclusion for
\emph{pseudocyclic} schemes with $k>1$ and $s>1+6(k-1)^2$.
For their pseudo-TI condition, when the diagonal is the only thin
relation the maximum agreement count must be at most $k$
\cite[Definition~1.1]{CP}. Knowing its average does not supply this
inequality. Their proof uses configurations of matchings.
Hirasaka, Kim and Ponomarenko~\cite[Theorem~1.1 and Corollary~1.2]{HKP}
obtain schurity and separability for two-valenced schemes from
saturation and a Desarguesian condition. They also derive a sufficient
large-rank condition for pseudocyclic schemes.
Theorem~\ref{thm:main} starts with equal valencies alone and also
improves the sufficient asymptotic coefficient for the structural
conclusions on the pseudocyclic subclass.

In terms of Problem~5.1 of~\cite{P}, the sufficient leading coefficient
in a quadratic rank bound thus falls from six to any fixed number
above one. The optimal threshold for forcing a Frobenius scheme remains
open. For infinitely many $k$, the non-Desarguesian planes in
Example~\ref{ex:plane} give obstructions at rank $k+3$
\cite[pp.~6--7]{P}. They leave a gap between linear and quadratic rank.
They are already pseudocyclic, so this obstruction does not apply to
the conclusion of Conjecture~5.4 alone.

\paragraph{Small valencies and additional structure.}
Ponomarenko~\cite[p.~7]{P} records the cases $k\le3$.
For $k=2$, Hirasaka~\cite[Lemma~4.2]{H}
gives symmetry. In this case $n$ is odd, so a nonprincipal real
projection of rank one is impossible. Its constant diagonal would
give a spanning vector with all entries equal in absolute value
and with zero sum. Thus the nonprincipal ranks, of average two, are
all two. For $k=3$, Hirasaka, Kyoung-Tark Kim and
Park~\cite{HKiP} proved the Frobenius conclusion. For $k=4$,
Park~\cite[\S4.1]{Park} proved pseudocyclicity and
Moon~\cite[Corollary~3.14]{Moon} proved the Frobenius conclusion.
In the commutative setting, the existence of a dual scheme already gives
a short argument, applicable in particular to abelian translation schemes
by standard duality~\cite[\S6]{MT}. In Section~\ref{sec:blocks} we
obtain the needed integrality for a quotient directly from the
rectangles between blocks. Neither main proof uses a classification
of permutation groups.

\subsection{Proof strategy}\label{sec:strategy}
The proof first finds many partial isomorphisms by counting conflicts.
The last step is to fill in missing images from incidence data.

Think of a proposed image $x\mapsto x'$ as a vertex. Two vertices are
compatible if they preserve the color of the pair. Fix two compatible
assignments of distinct points. Their common neighborhood has at least
$n$ elements, since the two intersection tables coincide. To find a
large clique there we count incompatible pairs in these neighborhoods
in the reverse order. The resulting bound is a third moment of an
average $P$ of projections onto the spaces spanned by the color
classes about a point.

Section~\ref{sec:mean} controls single columns of incidence matrices
using the same averaging operation. Section~\ref{sec:tensor} bounds
the third moment. Its main step compares a tensor on three copies
of the point set with the product of two copies of $P$ on the range
of that tensor. A large concentration of eigenvalues would then force
a partition forbidden by an exact trace identity. Section~\ref{sec:maps}
deduces part~\textup{(i)} of Theorem~\ref{thm:main}.

For part~\textup{(ii)}, Section~\ref{sec:limit} uses a weighted form
of the tensor comparison to extend even an approximate partial
isomorphism. The count within a single scheme gains a factor of two
by exposing five of the six pair colors on four points.
Section~\ref{sec:blocks} proves Theorem~\ref{thm:blocks} independently
of these estimates.

\paragraph{AI disclosure.}
Radu Curticapean initiated and directed an investigation into whether
methods for counting graph embeddings could help with graph isomorphism.
The proof of Ponomarenko’s conjecture grew out of that investigation.
Some tensor arguments in the proof parallel ideas from earlier
AI-assisted work in counting complexity, much of which remains
unpublished. AI systems developed the mathematical arguments, drafted
the manuscript, performed computational checks and reviewed the proofs.
No claim of authorship or priority is made.

\section{An average of projections}\label{sec:mean}

We work over $\R$ until the last section. Let $\al$ be the real span
of the color matrices and $\com$ its commutant on $V=\R^\Omega$.
We use the Frobenius inner product $\ip{U}{W}_F=\tr(U^TW)$.
Define
\[
 L(Z)=\sum_i B_iZB_i^T/v_i,\qquad
 Q_x=L(e_xe_x^T),\qquad P=\frac1n\sum_x Q_x=L(I)/n .
\]
For $x\ne z$ put $C_{xz}=|\{y:r(y,x)=r(y,z)\}|$ and set $C_{xx}=0$.
Write $c_*=\max_{x,z}C_{xz}$. The basic identities are
\begin{equation}\label{eq:CP}
   P=\frac sn I+\frac{C}{nk},\qquad
   C\one=(n-1)(k-1)\one .
\end{equation}
Indeed, two row colors agree exactly when their transposes agree.
The diagonal of $L(I)$ gets one unit per color, and off the diagonal
each agreement contributes $1/k$. For a fixed column, each of its
$n-1$ off-diagonal entries has $k-1$ partners in its row.

\begin{lemma}\label{lem:twirl}
$Q_x$ is the orthogonal projection onto $\al e_x$. The matrix $P$ is
central in $\al$, with $0<P\le I$, $P\one=\one$ and $\tr P=s$.
The map $L$ is self-adjoint with image in $\com$ and
$L(D)=nPD$ for $D\in\com$.
\end{lemma}
\begin{proof}
The vectors $B_i e_z$ have disjoint supports and squared lengths $v_i$.
Hence $L(e_xe_z^T)$ maps $B_i e_z$ to $B_i e_x$ for all $i$ and kills
the orthogonal complement of $\al e_z$. This proves the projection
claim for $x=z$. The multiplication table gives the same action of
each $B_j$ on both lists. The orthogonal complement is invariant
by transpose closure. Thus $L(e_xe_z^T)$ commutes with every $B_j$.
For $D\in\com$ we can move $D$ to the right in $L(D)$. Self-adjointness
follows by pairing transpose colors. The mean $P$ of the projections
lies in $\al$ by its formula and in $\com$ by the image property.
Each projection fixes $\one$ and $e_x$ for its own $x$, so their
mean fixes $\one$ and is positive definite. Each has trace $s$.
\end{proof}

\subsection{Column variance}\label{sec:variance}
We will transfer an incidence estimate between schemes using only
row inner products. For a fixed $x$, form the binary matrix
\[
 H_x(y,z)=\one[r(y,x)=r(y,z)] .
\]
Its column at $x$ is constant, and the sum of any other column is
the corresponding entry of $C$.

\begin{lemma}\label{lem:variance}
$\norm{(I-J/n)H_x}_{\op}^2\le k(k-1)$ for every $x$.
\end{lemma}
\begin{proof}
Take $u\perp\one$, $U=\operatorname{diag}(u)$ and $D=L(U)$.
The diagonal of $D$ is $(1-1/k)u$. Away from $x$, the column
$D e_x$ equals $H_x^T u/k$, whose entry at $x$ is zero.
For $A\in\com$ we have $\tr(Q_xA)=n(PA)_{xx}$ by
Lemma~\ref{lem:twirl}. Since $P$ commutes with $D$ and $D^T$, the
matrix $P^{-1}D^TD$ is positive semidefinite and in $\com$. Hence
\[
\begin{aligned}
 \norm{H_x^T u}^2/k^2
 &\le \norm{D e_x}^2
 =\tfrac1n\tr(Q_xP^{-1}D^TD)\\
 &\le\tfrac1n\tr(P^{-1}D^TD)
 =\ip{U}{D}_F=(1-1/k)\norm u^2 .
\end{aligned}
\]
The penultimate equality uses $L(P^{-1}D)=nD$ and self-adjointness.
Taking the supremum over unit $u\perp\one$ proves the bound.
\end{proof}

\subsection{What a partition forces}\label{sec:partition}
A partition into blocks whose equivalence is a union of colors will
be used twice. First it excludes nearly identical columns. Later it
excludes an excess of large eigenvalues of $P$.

\begin{lemma}\label{lem:blocks}
Suppose such a partition has $q$ classes. They have a common size
$b\equiv1\bmod k$. Let $F$ average within its classes. For an external
color, that is, a color between classes, each row and column of its
matrix meets any one class in at most one position of that color.
Moreover
\begin{equation}\label{eq:partition}
                \tr(FP)=1+(q-1)/k .
\end{equation}
\end{lemma}
\begin{proof}
Summing valencies inside the equivalence gives $b$, and $bF\in\al$.
For an external color $i$ the entries of $b B_iF$ count neighbors in
a given class. Each positive entry occurs also at a position of color
$i$ in the same row and class. Since $bB_iF\in\al$, all its positive
entries are therefore equal to one integer $d$. Thus $d\mid k$.
The support has row sum $kb/d$ and is a union of off-diagonal
colors, so $d\mid b$. This gives $d=1$, and transposition gives the
column assertion.

Distinct points of one class can agree only at witnesses within that
class. The sum of a row of $C$ within its own class is consequently
$(b-1)(k-1)$, by the count in~\eqref{eq:CP} restricted to the class.
Thus $\tr(FC)=q(b-1)(k-1)$. Substitution in~\eqref{eq:CP} yields
\eqref{eq:partition}.
\end{proof}

\begin{corollary}\label{cor:max}
If $n>6k^2$ then
\begin{equation}\label{eq:max}
 c_*\le 2k^2,\qquad
 \tr\big((C/(nk))^2\big)\le c_*/k .
\end{equation}
Uniformly as $k\to\infty$ with $n\ge k^3$ we have
$c_*\le(1+o(1))k^2$.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:variance} applied to a column gives
$C_{xz}(1-C_{xz}/n)\le k(k-1)$ for $x\ne z$.
Each count is at most $2k^2$ or at least $n-2k^2$.
The latter pairs, together with equality, form an equivalence.
Indeed their columns have Hamming distance at most $2k^2$, and a
distance at most $4k^2$ already forces the latter alternative.
The equivalence is a union of colors by~\eqref{eq:CP}.
A nonsingleton class would have more than $n/2$ points by
Lemma~\ref{lem:blocks}, so all points would be equivalent,
contradicting the average $k-1$. This proves the first bound.
For the second, sum $C_{xz}^2\le c_* C_{xz}$ and use~\eqref{eq:CP}.
Finally $C_{xz}/n\le2/k$ in the asymptotic range, giving the refinement
from the same variance inequality.
\end{proof}

\section{The diagonal tensor and the third moment}\label{sec:tensor}

The counting argument will use the centered matrix $W$ and the moment
$M$ given by
\begin{equation}\label{eq:M}
        W=P-(s/n)I=C/(nk),\qquad M=\tr(PW^2).
\end{equation}
The factor $P$ reduces the contribution of small eigenvalues. We now
control the large ones by coupling three copies of $P$.

\subsection{A positive functional on three copies}\label{sec:weighted}
Subscripts on operators indicate tensor slots on $V^{\otimes3}$.
For example $P_1=P\otimes I\otimes I$. Define
\[
 \Delta=\sum_x e_x^{\otimes3},\qquad
 X=\frac1n\sum_i B_i^{\otimes3}/v_i^2,\qquad
 \tau(Z)=\tr(XZ).
\]
For $Z\in\al^{\otimes3}$ we have
\begin{equation}\label{eq:delta}
            \tau(Z)=n\ip{\Delta}{Z\Delta}.
\end{equation}
On a tensor of three basis matrices both sides vanish unless their
colors coincide, when both equal $n^2v_i$ for the common color $i$.
The matrix $X$ is symmetric by transpose closure. Applying
\eqref{eq:delta} to its spectral projections, which are polynomials
in $X$, proves $X\ge0$. Since every $A\in\al$ has constant diagonal,
\begin{equation}\label{eq:pairs}
          \tau(A_1 B_2)=\tr(A)\tr(B)\qquad(A,B\in\al).
\end{equation}
This holds for any two distinct slots. In particular $\tau(I)=n^2$.
All the $P_i$ commute with $X$ by centrality. We use $\tau$ on their
joint spectral projections with $X$. No cyclic property of $\tau$
on the full algebra is needed.

This argument is related to the Krein conditions for coherent
configurations~\cite{Hob} and to the absolute bound for ranks of
entrywise products~\cite{HW,IM}. For a symmetric scheme let $D_i$ be the
primitive projections and write $nD_i\circ D_j=\sum_l q_{ij}^l D_l$
for the scaled entrywise product. Equation~\eqref{eq:delta} gives
$\tau(D_i\otimes D_j\otimes D_l)=q_{ij}^l\rk D_l$. We prove the weighted estimate
we need directly on the full real tensor space.

\begin{lemma}[Weighted rank bound]\label{lem:rank}
Let $\Pi$ project orthogonally onto the range of $X$.
For any spectral projection $F$ of $P$, including a sum of
eigenspace projections,
\[
                 \tr(F_1 P_1^2P_2^2\Pi)\le s\tr(FP).
\]
\end{lemma}
\begin{proof}
First the trace of left multiplication by $FP^2$ on $\com$ is
$\tr(FP)$. Indeed the map $Z\mapsto FP L(Z)$ has image in $\com$
and there acts by left multiplication by $nFP^2$. Its trace on
all matrices is
\[
  \sum_i \tr(FP B_i)\tr(B_i)/v_i=n\tr(FP),
\]
using matrix units to compute the trace of $Z\mapsto AZB$.
The induced map on the quotient by $\com$ is zero.

Next consider the map
\[
 T:\com\otimes\com\longrightarrow V^{\otimes3},\qquad
 D\otimes D'\longmapsto (D\otimes D'\otimes I)\Delta .
\]
Its image contains the range of $X$. Indeed the column of $nX$ at
$(a,b,x)$ equals $T(L(e_ae_x^T)\otimes L(e_be_x^T))$.
At third coordinate $y$, only the color $i=r(y,x)$ survives, giving
$B_i e_a\otimes B_i e_b/v_i^2$.

The map $T$ intertwines the tensor product of left multiplications
by $FP^2$ and $P^2$ with $F_1P_1^2P_2^2$. Both are positive semidefinite
operators for the respective Euclidean products. Each eigenspace
on the image is covered by the corresponding domain eigenspace, by
applying a spectral polynomial. The trace on the range of $X$ is at
most the trace on the image and hence at most the domain trace.
The first calculation gives that trace as $\tr(FP)\tr(P)$.
\end{proof}

\begin{lemma}[Product estimate]\label{lem:product}
For every spectral projection $F$ of $P$,
\begin{equation}\label{eq:product}
 \norm{F_1(X-P_1P_2\Pi)}_F^2
 \le (1-1/k)\tr(F(I-P))\le\rk F .
\end{equation}
\end{lemma}
\begin{proof}
Expanding the square and using Lemma~\ref{lem:rank} bounds it by
$\tau(F_1 X)-2\tau(F_1P_1P_2)+s\tr(FP)$.
The middle trace is $s\tr(FP)$ by~\eqref{eq:pairs}. By
\eqref{eq:delta}, the two equal factors in slots two and three
have zero-one entries, so
\[
 \tau(F_1 X)=\sum_i\tr(F B_i B_i^T)/v_i^2
            =(n/k)\tr(FP)+(1-1/k)\tr F .
\]
Use $s=n/k+1-1/k$ to conclude.
\end{proof}

\subsection{From spectral concentration to a partition}\label{sec:round}
A product of two large eigenvalues cannot be close to a product in
which one factor is much smaller. We apply this observation twice to
force a large spectral projection to be almost closed under entrywise
multiplication.

Write $E_t=\one_{[1/t,\infty)}(P)$ and $R(t)=\rk E_t$ for $t\ge1$.
For any spectral projection $F\le E_u$ we have
\begin{equation}\label{eq:tail}
 \tau\big(F_1(E_t)_2(I-E_{2t})_3\big)\le 8ut\rk F .
\end{equation}
Indeed restrict to the indicated subspace in the range of $X$.
For simultaneous eigenvalues $x,y,z$ of $X,P_1P_2,P_1P_3$ we have
$x>0$, $y\ge1/(ut)$ and $0\le z\le y/2$. Consequently
\[
  (x-y)^2+(x-z)^2\ge(\sqrt{10}-3)xy\ge xy/8 .
\]
Dividing by $xy$ and minimizing first in $x/y$ gives
$2\sqrt{2(1+h^2)}-2(1+h)$ with $h=z/y$, decreasing for $0\le h\le1/2$.
Sum the two squares. Exchanging slots two and three turns the second
square into the first on a disjoint subspace, so their sum is at most
$\rk F$ by~\eqref{eq:product}. This proves~\eqref{eq:tail}.

\begin{lemma}\label{lem:tail}
For $1\le t\le k/16$ we have $R(t)\le 2^{15}t^2$.
\end{lemma}
\begin{proof}
Suppose instead $R(t)>2^{15}t^2$. Put $E=E_{4t}$ and $R=R(4t)$.
The mass $\tau(E\otimes E_t\otimes I)$ is $R R(t)$ by~\eqref{eq:pairs}.
By~\eqref{eq:tail} at most
$32t^2R$ of it lies outside $E_{2t}$ in slot three. The rest has mass
at most $R(t)R(2t)$ by the marginal on slots two and three. Therefore
\[
                  R-R(2t)\le 32t^2 R/R(t).
\]
In $E\otimes E\otimes I$ discard slot two outside $E_{2t}$, at cost
$R(R-R(2t))$, and apply~\eqref{eq:tail} with $2t$ to what remains.
By~\eqref{eq:delta} this gives
\begin{equation}\label{eq:eta}
 \eta=1-\frac n{R^2}\sum_{x,y}E(x,y)^3
 =\frac{\tau(E\otimes E\otimes(I-E))}{R^2}
 \le\frac{32t^2}{R(t)}+\frac{64t^2}{R}<\frac3{1024}.
\end{equation}

Write $g_{xy}=n E(x,y)/R=\ip{u_x}{u_y}$ for the unit vectors
$u_x=\sqrt{n/R}\,E e_x$. The multisets of entries of every row of $E$
are the same since $E\in\al$. Thus for each $x$,
\[
 \sum_y g_{xy}^2=n/R,\qquad
 \sum_y g_{xy}^2(1-g_{xy})=\eta n/R .
\]
The entries with $g_{xy}\le1-1/200$ contribute at most $200\eta n/R$
to the first sum. Hence more than $2n/(5R)$ points have
$\norm{u_x-u_y}<1/10$. If $g_{xz}\in[1/4,7/8]$, all these $y$ have
$g_{zy}\in[3/20,39/40]$. On this interval $h^2(1-h)>1/60$, in
contradiction to the second sum at $z$.

It follows that $g_{xz}>7/8$ defines an equivalence. Indeed two
steps of length less than $1/2$ give distance less than one and hence
inner product greater than $1/2$, which must exceed $7/8$ by the gap.
This equivalence is a union of colors. Let $F$ average on its $q$
classes. The size estimate gives $q\le 5R/2$, and summing $E$ within
classes gives $\tr(FE)\ge7R/8$. Thus $P\ge E/(4t)$ and
Lemma~\ref{lem:blocks} give
\[
     \frac{7R}{32t}\le\tr(FP)=1+\frac{q-1}{k}
                \le1+\frac{5R}{32t}.
\]
This forces $R\le16t$, contradicting $R\ge R(t)>2^{15}t^2$.
\end{proof}

\begin{corollary}\label{cor:moment}
For $n>6k^2$ we have $M\le32+3\cdot2^{15}$.
\end{corollary}
\begin{proof}
The eigenvalues $\lambda\le16/k$ of $P$ contribute at most
$(16/k)\tr(W^2)\le32$ by~\eqref{eq:max}. Each larger eigenvalue
contributes at most $\lambda^3$ since $s/n\le2/k$. If $T=k/16\ge1$,
their cubes sum to at most
\[
     R(T)/T^3+\int_1^T 3R(t)t^{-4}\,dt\le3\cdot2^{15},
\]
by writing each cube as $T^{-3}$ plus the integral from $1/\lambda$
to $T$ and applying Lemma~\ref{lem:tail}. For $T<1$ there are no
larger eigenvalues.
\end{proof}

\section{Finding and completing partial isomorphisms}\label{sec:maps}

Compare two schemes on $\Omega,\Omega'$ with aligned intersection
tables. Primes denote the target data, with colors renamed by the
prescribed correspondence. Two assignments $(x,x'),(y,y')$ are
\emph{compatible} if $r(x,y)=r'(x',y')$. This relation is symmetric
and includes loops. A clique is precisely the graph of a partial
isomorphism, since color $0$ detects equality in either coordinate.

\subsection{Counting common neighbors}\label{sec:codegree}
The number of common compatible assignments depends only on the two
pair colors $t=r(x,y)$ and $a=r'(x',y')$. It equals
\[
                  N_{ta}=\sum_{i,j}p_{ij}^t p_{ij}^a ,
\]
by reading paths from the first point to the second through each
candidate. In particular $N_{tt}\ge n$ since the summands before
squaring are integers with sum $n$.

\begin{lemma}\label{lem:codegree}
Let $A_i=B_i/\sqrt{n v_i}$, the orthonormal basis of $\al$ for the
Frobenius product. Then
\begin{align}
 \sqrt{v_t v_a}\,N_{ta}
 &= k\ip{A_t}{C A_a}_F,\qquad N_{ta}\le k c_* &&(t\ne a),
 \label{eq:bad}\\
 N_{tt}&=n-k+1+\ip{A_t}{C A_t}_F\le n+kc_* &&(t\ne0).
 \label{eq:good}
\end{align}
\end{lemma}
\begin{proof}
Since $A_i^TA_t\in\al$ and $\sum_i A_i A_i^T=P$, Parseval gives
\[
 \ip{A_t}{P A_a}_F
 =\sum_{i,j}\ip{A_t}{A_i A_j}_F\ip{A_a}{A_i A_j}_F
 =\frac{\sqrt{v_t v_a}}{n}
      \sum_{i,j}\frac{p_{ij}^t p_{ij}^a}{v_i v_j}.
\]
For $t\ne a$ the terms with $i=0$ or $j=0$ vanish, even when one
of $t,a$ is zero. For $t=a\ne0$ there are two such terms, each with
denominator $k$ instead of $k^2$. Substitution of~\eqref{eq:CP} yields
the identities. For the bounds use
$\ip{A_t}{C A_a}_F\le c_*\ip{A_t}{J A_a}_F
=c_*\sqrt{v_t v_a}$.
\end{proof}

There are $H=n^2(n-1)k$ ordered compatible pairs of distinct
assignments. Choose such a pair $u,v$ uniformly and let $T$ be
its common neighborhood, including $u,v$. For a set $S$ of assignments
let $D(S)$ count ordered incompatible pairs in $S$.
\begin{lemma}\label{lem:mean}
$\displaystyle \EE[D(T)]/n^2\le k^3 M/(n-1)$.
\end{lemma}
\begin{proof}
Count an ordered incompatible pair first. There are $n^2v_t v_a$
choices with colors $t\ne a$, then at most $N_{ta}^2$ choices for
$u,v$, on dropping their mutual conditions. Thus by~\eqref{eq:bad},
\begin{equation}\label{eq:paircount}
 H\EE[D(T)]\le n^2\sum_{t\ne a}v_t v_a N_{ta}^2
 \le n^2 k^2\sum_a\norm{C A_a}_F^2
 = n^2 k^2\tr(P C^2).
\end{equation}
Use $\tr(P C^2)=(nk)^2 M$ and divide by $Hn^2$.
\end{proof}

\subsection{Completion by one column}\label{sec:extension}
Here is why a large clique is useful. On the target side of the
comparison we can reconstruct a missing column from the inner products
of rows on the source side.

\begin{lemma}\label{lem:extension}
Suppose $f:S\to\Omega'$ is a partial isomorphism, $m=|S|>0$ and
$x\in\Omega\setminus S$. Some $z'\in\Omega'$ is compatible as the
image of $x$ with a fraction $p$ of the assignments in $f$, where
\begin{equation}\label{eq:extend}
                p\ge1/k,\qquad mp(1-p)\le k(k-1).
\end{equation}
If $mp>kc_*$ then $x\mapsto z'$ extends $f$.
\end{lemma}
\begin{proof}
Restrict $H_x$ to the rows of $S$. Define corresponding target rows by
\[
          H'(y,z')=\one[r'(f(y),z')=r(y,x)],\qquad y\in S .
\]
The two row Gram matrices agree. Their entry at $y,w$ is
$p_{ij^*}^{r(y,w)}$ with $i=r(y,x)$ and $j=r(w,x)$.
Centering the restricted source columns over $S$ gives operator norm
at most $\sqrt{k(k-1)}$ by Lemma~\ref{lem:variance}, since this
centering annihilates the original column means and both restriction
and centering are contractions. The row Gram identity transfers the
bound to the centered target matrix.

Each column of $H'$ with fraction $p$ of ones thus satisfies the second
inequality of~\eqref{eq:extend}. The fractions sum to $k$ by the row
sums. Their squares sum to at least one, by evaluating the row Gram
matrices on $\one/m$ and using the all-ones source column at $x$.
Hence some $p\ge1/k$. Its assignment shares at least $mp$ common
neighbors with each assignment in $f$, as the latter form a clique.
Equation~\eqref{eq:bad} gives the last assertion.
\end{proof}

\subsection{The exact number of maps}\label{sec:order}
Self-comparison means comparing a scheme with itself under the
identity color correspondence. Here we need a strict majority of
initial pairs to extend. For any other prescribed correspondence,
even a permutation of the colors of the same scheme, one successful
pair suffices.

\begin{lemma}\label{lem:order}
Assume $n-kc_*>c_*$. If more than half of the $H$ initial pairs
extend in self-comparison, the scheme is schurian with automorphism group
of order $nk$, free on ordered distinct pairs, and is pseudocyclic.
For any aligned target for which one isomorphism exists, all $nk$
isomorphisms can then be listed in deterministic polynomial time.
\end{lemma}
\begin{proof}
Two isomorphisms agreeing at two distinct points have their graphs in
one common neighborhood of size at most $n+kc_*$ by~\eqref{eq:good}.
Their graphs therefore share at least $n-kc_*>c_*$ assignments.
Different images of any point would agree at all these witnesses, which
is impossible. Indeed $C$ is determined as a linear combination of
color matrices by~\eqref{eq:CP} and Lemma~\ref{lem:twirl}, so both
schemes have the same maximum $c_*$.

Each automorphism accounts for $n(n-1)$ ordered pairs of distinct
assignments. Thus the group has order greater than $nk/2$. By the
two-point uniqueness just proved it acts freely on each off-diagonal
color of size $nk$. Its order divides $nk$, hence equals $nk$. It
acts transitively on each such color and therefore also on points.
For $k>1$ this is a Frobenius action, so the scheme is pseudocyclic
by~\cite[Theorem~2.1]{MP}. For $k=1$ the agreement counts vanish
and~\cite[Theorem~2.2]{MP} applies.

If an isomorphism exists, the isomorphisms form a coset of this group.
Fix two distinct source points of pair color $t$. All $nk$ target
pairs of that color extend uniquely. For each choice, group points on
either side by the two successive colors on paths between the chosen
points. The cell sizes are $p_{ij}^t$. At most $N_{tt}-n\le kc_*$
points are in nonsingleton cells since $h\le h(h-1)$ for $h\ge2$.
Singletons give more than $c_*$ forced images. The remaining images
are uniquely distinguished by their colors from those images.
For example, scanning all candidate images and all witnesses for each
source point costs $O(n^3)$ color comparisons per target pair. The
whole procedure uses only the explicit colors and the given correspondence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(i)}]
Under $n\ge2^{20}k^3$, Corollary~\ref{cor:moment} and
Lemma~\ref{lem:mean} give
\[
        \EE[D(T)]/n^2\le\frac{k^3(32+3\cdot2^{15})}{n-1}<1/10.
\]
Thus more than half the initial pairs have $D(T)<n^2/5$.
For each such pair remove members of $T$ incompatible with at least
$2n/5$ members of $T$. Since $|T|\ge n$, more than $n/2$ remain,
including $u,v$. Any two retained assignments have more than
$n/5>kc_*$ common neighbors in $T$ by Corollary~\ref{cor:max}, so
form a compatible pair by~\eqref{eq:bad}.

The resulting clique of size $m>n/2$ extends by
Lemma~\ref{lem:extension}. Indeed~\eqref{eq:extend} gives
$m(1-p)\le k^2(k-1)$ and hence $mp\ge m-k^3>kc_*$. Repeat until
every point is assigned. This works for every aligned target, in
particular for self-comparison. Since $n-kc_*>c_*$, the conclusions
now follow from Lemma~\ref{lem:order}.
\end{proof}

\section{The asymptotic bound for every coefficient above one}\label{sec:limit}

Fix $\epsilon>0$. Throughout this section $k\to\infty$ and
$n\ge(1+\epsilon)k^3$, with no upper bound on $n$. Write
$\beta=1/(1+\epsilon)<1$. By Corollary~\ref{cor:max},
\begin{equation}\label{eq:slack}
                 kc_*\le(\beta+o(1))n .
\end{equation}
The previous counting argument now gives too few guaranteed
extensions. We strengthen it in two ways. We recover a full map
from a dense list of assignments with few conflicts, and we improve
the count for self-comparison.

\subsection{Concentration of the spectrum}\label{sec:concentrate}
We first show that the principal eigenvector accounts for almost all
of the moment~\eqref{eq:M}. Control of the rest will let us count
conflicts inside smaller neighborhoods.

\begin{lemma}\label{lem:concentrate}
Uniformly in the stated range,
\[
  \tr W^2=O(\log k),\qquad M=1+o(1),\qquad
  \tr P^3=O(1+n/k^3).
\]
\end{lemma}
\begin{proof}
Give each simultaneous eigenspace of $X,P_1,P_2,P_3$ probability
$\tau(F)/n^2$, with $F$ its orthogonal projection. Write $Z$ for
the eigenvalue of $k^2X$ and $A,B,D$ for those of $kP_1,kP_2,kP_3$.
Then $Z>0$ almost surely. By~\eqref{eq:pairs}, $A,B,D$ are pairwise
independent with the empirical eigenvalue law of $kP$.
For any first-slot spectral projection $F$ of $P$, \eqref{eq:product}
gives
\begin{equation}\label{eq:localized}
 \EE\left[\one_{F_1}\frac{(Z-AB)^2}{Z}\right]
  =\frac{k^2}{n^2}\norm{F_1(X-P_1P_2\Pi)}_F^2
  \le \frac{k^2}{n^2}\rk F ,
\end{equation}
where $\one_{F_1}$ selects the event that the first slot lies in
$F$. The factor $1/Z$ cancels the eigenvalue in the probability
weight. With $F=I$, comparison to $\sqrt Z$ for the pairs $A,B$ and
$A,D$ gives
\[
  \EE[A(\sqrt B-\sqrt D)^2]\le4k^2/n ,
\]
using $(\sqrt Z-\sqrt{AB})^2\le (Z-AB)^2/Z$.

Now $\EE A=ks/n=1+o(1)$ and
$\Var A=(k^2/n)\tr W^2\le\beta+o(1)$ by~\eqref{eq:max}
and~\eqref{eq:slack}. For some fixed $d,\eta>0$ we have
$p=\Pr(A<d)\le1/2-\eta$. Indeed Cauchy--Schwarz gives
$1-p\ge(\EE A-d)^2/\EE[A^2]$ for $d<\EE A$ and the limiting lower
bound at $d=0$ is at least $1/(1+\beta)>1/2$.
Put $v=\Var\sqrt B$. The part of
$\EE[(\sqrt B-\sqrt D)^2]=2v$ from $A<d$ is at most $4pv$,
by subtracting the common mean of the roots, using
$(a-b)^2\le2a^2+2b^2$ and pairwise independence.
Thus $d(2-4p)v\le4k^2/n$, so $v=O(k^2/n)$.

For $\lambda\le16/k$ we have
$|k\lambda-\EE B|\le(4+\sqrt{\EE B})|\sqrt{k\lambda}-\sqrt{\EE B}|$.
Consequently
\[
 \sum_{\lambda\le16/k}(\lambda-s/n)^2
 \le O(n/k^2)\,\EE[(\sqrt B-\sqrt{\EE B})^2]=O(1),
\]
since the expectation is at most $2v$. For $\lambda>16/k$ group the
reciprocals $1/\lambda$ into intervals $[t,2t)$ for dyadic $t\ge1$.
Each contains at most $2^{15}(2t)^2$ eigenvalues by
Lemma~\ref{lem:tail}, truncating the upper endpoint at $k/16$ if
necessary. Thus their squares sum to $O(\log k)$ and their cubes to
$O(1)$, with multiplicities throughout. The smaller eigenvalues have
cube sum at most $n(16/k)^3$.

For every fixed $t\ge1$ we eventually have $E_t=J/n$.
Indeed if the columns of $E_t$ are not all identical, their coincidence
classes form an equivalence which is a union of colors, since squared
distances are computed from $E_t^2=E_t$. Choose a color attaining
minimum positive distance $\delta$. Around any column, its $k$
neighbors of this color give distinct columns by
Lemma~\ref{lem:blocks}. In the range of $E_t$ the open balls of radius
$\delta/2$ at these neighbors are disjoint and lie inside a ball of
radius $3\delta/2$ at the original column. This gives
$k\le3^{R(t)}$, impossible by Lemma~\ref{lem:tail}. Identical columns
force $E_t=J/n$ since it fixes $\one$.

Excluding $\one$, the sum of cubes for $\lambda>16/k$ is therefore
$o(1)$, since the dyadic intervals starting at any fixed dyadic $t$
cost $O(1/t)$ in total. The smaller eigenvalues contribute $O(1/k)$
to $M$ by their centered square sum. The contribution of $\one$ is
$(1-s/n)^2=1+o(1)$, as required.
\end{proof}

\subsection{The weighted tensor estimate}\label{sec:weightedlimit}
The matrix used below to complete an assignment can have large
operator norm on a few eigenspaces. We need an estimate with the
corresponding weights in all three slots.

\begin{lemma}\label{lem:weightedlimit}
With the probability law above,
$\EE[ABD\,|Z-1|]=o(1)$.
\end{lemma}
\begin{proof}
Sort the variables $A,B,D$ as $a\ge h\ge l$ and put $Y=al$, $U=ABD$.
For each ordering apply~\eqref{eq:localized} with the slot of $a$
first and that of $l$ second. Bound $U$ by $a^3$ and drop the
ordering restriction after this replacement. Summing over the
first-slot eigenvalues with weight $(k\lambda)^3$ yields
\[
  \EE[U(Z-Y)^2/Z]\le 6k^5\tr(P^3)/n^2=o(1)
\]
by Lemma~\ref{lem:concentrate}.

That lemma also gives $\EE[A^3]=(k^3/n)\tr P^3=O(1)$ and
$\Var A=O(k^2\log k/n)=o(1)$. Thus $A,B,D$ converge to one in mean
square. By pairwise independence $\EE[(ah)^3]=O(1)$, bounding the
maximum by the sum over the three pairs. Since $U\le(ah)^{3/2}$
and $UY\le(ah)^{5/2}$, both $U$ and $UY$ have uniformly bounded
$6/5$ moments. They converge to one in probability and hence also in
mean absolute deviation, by truncation. Now
$Z\le2Y+(Z-Y)^2/Z$ gives $\EE[UZ]=O(1)$, so Cauchy--Schwarz gives
$\EE[U|Z-Y|]=o(1)$. Together with $\EE|UY-U|=o(1)$ this proves
the lemma.
\end{proof}

\subsection{Extending an approximate map}\label{sec:dense}
We use an average of partial isometries to predict missing images.
Entrywise nonnegativity turns the tensor estimate into a bound on
the cost of splitting a column among several candidates.

\begin{lemma}\label{lem:dense}
Fix $\rho>0$. Suppose along a sequence in our range that
$f:S\to\Omega'$ is injective with $m=|S|\ge\rho n$ and preserves
all but $o(m^2)$ ordered pair colors. For all sufficiently large $k$
an isomorphism exists containing every assignment compatible with the
entire list $\{(y,f(y)):y\in S\}$.
\end{lemma}
\begin{proof}
Define a matrix from source to target by
\[
 V=\frac{k}{m}\sum_{y\in S}\sum_i
                 B'_i e_{f(y)} e_y^T B_i^T/v_i .
\]
Each inner sum identifies the corresponding column spaces by the
argument of Lemma~\ref{lem:twirl}, so $B'_i V=V B_i$. In particular
$P' V=VP$. On the $\lambda$-eigenspace of $P$, $V$ has norm at most
$kn\lambda/m$. Indeed for unit source and target vectors $u,u'$ in
the corresponding eigenspaces, the absolute matrix coefficient of
each partial isometry is bounded by
$\norm{Q_y u}\norm{Q'_{f(y)}u'}$. Before scaling, the sum is at most
\[
   \left(\sum_{y\in S}\norm{Q_y u}^2
               \sum_{y\in S}\norm{Q'_{f(y)}u'}^2\right)^{1/2}
   \le n\lambda
\]
by injectivity and the definition of $P,P'$.

The color identification preserves products, transpose and trace,
since trace is $n$ times the diagonal coefficient. Its tensor cube
therefore identifies the joint spectral projections of $X,P_1,P_2,P_3$
with the corresponding target projections, by polynomial interpolation.
For each such projection $G$ we have
$\norm{G\Delta}^2=\tau(G)/n=\norm{G'\Delta'}^2$ by~\eqref{eq:delta}.
The operator $V^{\otimes3}$ intertwines these projections and has norm
at most $\rho^{-3}ABD$ on the corresponding subspace. Summing the
bounds on the subspaces gives
\[
 \frac1n\left|\ip{\Delta'}{V^{\otimes3}(k^2X-I)\Delta}\right|
 \le \rho^{-3}\EE[ABD\,|Z-1|]=o(1)
\]
by Lemma~\ref{lem:weightedlimit}. The kernel of $X$ has zero weight
on $\Delta$ by~\eqref{eq:delta}.

For a matrix $L$ from source to target, $\ip{\Delta'}{L^{\otimes3}\Delta}$
is the sum of its entry cubes. Expand $X$, use $V B_i=B'_i V$, and
distribute the negative term over the $n$ choices of target row $z$.
Dropping the extra nonnegative diagonal-color contribution
$(k^2-1)\sum_{z,x} V_{zx}^3/n^2$ gives
\begin{equation}\label{eq:cubes}
 0\le \frac1{n^2}\sum_{z,x}\sum_i
 \left[\left(\sum_{w:r'(z,w)=i} V_{wx}\right)^3
       -\sum_{w:r'(z,w)=i} V_{wx}^3\right]\le o(1).
\end{equation}
Every bracket is nonnegative.

The entry $V_{zx}$ is the fraction of $S$ compatible with $x\mapsto z$,
plus $(k-1)/m$ if that assignment itself is listed. Hence
$V_{f(y),y}\ge1-o(1)$ for $m-o(m)$ indices $y$ by the hypothesis.
For each such $y$ and every $x$, take $z=f(y)$ and $i=r(y,x)$.
Then the sum inside the cube in~\eqref{eq:cubes} is
$t=(V B_i)_{zx}\ge V_{zy}$. If all entries of column $x$ are below
$1-\delta$ for some fixed $0<\delta<1$, this bracket is at least
$t(t^2-(1-\delta)^2)$, bounded away from zero. Since $m\ge\rho n$
and these rows are distinct, there can be only $o(n)$ such columns.

Thus for a threshold $1-o(1)$ tending to one sufficiently slowly,
all but $o(n)$ columns have an entry at least that large. Indeed one
can use successive thresholds $1-1/j$ once the exceptional fraction
is at most $1/j$. Take all entries above or at this threshold.
They include every assignment compatible with the original list.
They are injective in both directions. Each is compatible with
$(1-o(1))m$ original assignments since $k/m=o(1)$, so two sharing
one coordinate would give more than $c_*$ agreement witnesses for two
distinct points in the other scheme.

We now show that the selected assignments form a clique. Put
$N_*=k(n-1)(k-1)/n$. Subtract the constant eigenspace in~\eqref{eq:bad},
replacing $C$ by $C-(n-1)(k-1)J/n$. As in~\eqref{eq:paircount},
\begin{equation}\label{eq:deviation}
 \sum_{t\ne a}v_t v_a(N_{ta}-N_*)^2
 \le k^2(nk)^2\big(M-(1-s/n)^2\big)=o(n^2 k^4).
\end{equation}
Here $\ip{A_t}{J A_a}_F=\sqrt{v_t v_a}$, and the last equality is
Lemma~\ref{lem:concentrate}. Since $N_*=O(k^2)=o(m)$ and each weight
for two off-diagonal colors equals $k^2$, just $o(k^2)$ ordered pairs
of distinct off-diagonal colors have $N_{ta}\ge m/2$. Every mismatch
among the selected assignments is of this type, since two selected
assignments have $(1-o(1))m$ common neighbors on the original list.
For each fixed assignment and source color there are at most $k$
selected partners by injectivity. Thus each has only $o(k^3)=o(n)$
incompatible partners. Any two now have $(1-o(1))n>kc_*$ common
neighbors among the selected assignments, by~\eqref{eq:slack}.
Equation~\eqref{eq:bad} proves the clique claim.

Finally apply Lemma~\ref{lem:extension} with the current clique size
$m'=(1-o(1))n$. From~\eqref{eq:extend},
$1-p\le k^3/m'\le\beta+o(1)$. Since $\beta<1$, substituting the
resulting positive lower bound on $p$ gives $1-p=O(k^2/n)$.
Thus $m'p>kc_*$ at every step by~\eqref{eq:slack}. This completes
the isomorphism.
\end{proof}

\subsection{The cost of a failed extension}\label{sec:failure}
Return to the uniform ordered initial pair $u,v$ and its common
neighborhood $T$. We show that, with few exceptions, failure to extend
forces almost every ordered pair in $T$ to be incompatible.

\begin{lemma}\label{lem:failure}
Outside $o(H)$ initial pairs, either $u,v$ extend to an isomorphism
or $D(T)\ge(1-o(1))n^2$.
\end{lemma}
\begin{proof}
Always $n\le |T|\le n+kc_*=O(n)$. The common off-diagonal color $t$
of the initial pair is uniform. By~\eqref{eq:good},
\[
 \sum_{t\ne0}(N_{tt}-n)\le\sum_t\ip{A_t}{C A_t}_F
 =\tr(CP)=nk\tr(W^2),
\]
since $\tr W=0$. Dividing by $s-1$ gives mean excess
$O(k^2\log k)=o(n)$. Thus with probability $1-o(1)$ we have
$|T|=n+o(n)$. The set $T$ is a union of Cartesian products of
corresponding cells of equal size $h=p_{ij}^t$. The products with
$h\ge2$ contain at most $2(N_{tt}-n)$ elements in total by
$h^2\le2h(h-1)$. Removing them leaves an injective list.

For $w\in T$ write $L_w$ for the members of $T$ compatible with $w$.
With probability $1-o(1)$ we also have
$\sum_{w\in T}D(L_w)=o(n^3)$. Indeed, count an incompatible pair
first and choose $u,v,w$ among its common neighbors. Summing over
initial pairs gives the upper bound
\[
           n^2\sum_{t\ne a}v_t v_a N_{ta}^3=o(Hn^3).
\]
To see the last estimate, use
$N_{ta}^3\le4N_*^3+4|N_{ta}-N_*|^3$.
The constant term contributes $O(n^4 k^6)$ since $\sum_t v_t=n$.
The deviations contribute $o(n^5 k^4)$ by~\eqref{eq:deviation} and
$|N_{ta}-N_*|=O(n)$ from~\eqref{eq:bad}. Both have the required order
as $k^3=O(n)$. Both high probability assertions follow by Markov's
inequality with thresholds tending to zero sufficiently slowly.

Suppose along a subsequence some initial pairs satisfying both estimates
fail to extend yet have $D(T)\le(1-\delta)n^2$ for some fixed
$\delta>0$. Then $\sum_{w\in T}|L_w|\ge\delta n^2$.
A positive fraction of $w$ have $|L_w|\ge\delta n/2$, so one of these
has $D(L_w)=o(n^2)$. Removing the nonsingleton products costs $o(n)$
assignments. The remaining injective list satisfies
Lemma~\ref{lem:dense} with $\rho=\delta/3$. Both $u,v$ are compatible
with its entirety. This contradicts failure to extend.
\end{proof}

\subsection{Comparing a scheme with itself}\label{sec:factor}
For any aligned target, Lemmas~\ref{lem:mean} and~\ref{lem:concentrate}
give $\EE[D(T)]/n^2\le\beta+o(1)$. For the group order we need a
stronger bound. Self-comparison makes the two realizations of a
partial color pattern identically distributed.

\begin{lemma}\label{lem:factor}
For self-comparison $\EE[D(T)]/n^2\le\beta/2+o(1)$.
\end{lemma}
\begin{proof}
Ignore incompatible pairs involving a nonsingleton product in $T$.
Their total contribution over all initial pairs is $o(Hn^2)$
by the mean excess estimate in Lemma~\ref{lem:failure} and the
uniform bound $|T|=O(n)$.

In the one scheme consider ordered lists $(\alpha,\gamma,x,y)$ with
$\alpha\ne\gamma$, in which $x,y$ belong to singleton cells for the
two anchors $\alpha,\gamma$. Group them by their five colors
\[
 r(\alpha,\gamma),\quad r(\alpha,x),\quad r(x,\gamma),\quad
 r(\alpha,y),\quad r(y,\gamma).
\]
Each realized record occurs exactly $nk$ times, once for each
anchor pair of the given color, since the cell sizes depend only on
that color. Two realizations give the source and target of a comparison.
If the missing color $r(x,y)$ takes $h$ possible values, two independent
uniform realizations disagree with probability at most
$1-1/h\le(h-1)/2$, by Cauchy--Schwarz.

Sum $h-1$ over the retained lists. For fixed $x,y$ with color $t$,
any alternative $a$ requires that the two colors on the path from $x$
through $\alpha$ to $y$ also occur over $a$, using transpose colors
where necessary. There are at most
$\sum_{i,j:p_{ij}^a>0}p_{ij}^t\le N_{ta}$ choices for $\alpha$ and
likewise for $\gamma$. If the last color can vary, neither $t$ nor $a$
is diagonal, since equality is determined by the singleton cells.
The sum of $h-1$ is therefore at most
$\sum_{t\ne a,\ t,a\ne0} n v_t N_{ta}^2$.
For each record there are $(nk)^2$ ordered comparisons among $nk$
lists. Multiplication of the last bound by $nk/2$ bounds the retained
disagreements by
\[
             \frac{n^2}{2}\sum_{t\ne a}v_t v_a N_{ta}^2 ,
\]
where we used $v_a=k$ and then enlarged the sum.
Each retained ordered incompatibility occurs exactly once.
Now use~\eqref{eq:paircount} and Lemma~\ref{lem:concentrate}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(ii)}]
By Lemma~\ref{lem:failure} the fraction of failures is at most
$\beta+o(1)$ between two schemes and at most $\beta/2+o(1)$ within
one scheme. Since $\beta<1$, some initial pair extends for every
aligned target and more than half extend for self-comparison.
As $n-kc_*>c_*$ by~\eqref{eq:slack} for large $k$,
Lemma~\ref{lem:order} proves all the claims.
\end{proof}

\section{Commutative schemes with blocks}\label{sec:blocks}

We now prove Theorem~\ref{thm:blocks}. We use only the elementary
partition argument of Lemma~\ref{lem:blocks} from the preceding proof.
The main point is to recover arithmetic information on the quotient
from the action of its projections on a different set of indices.

\subsection{An integrality test}\label{sec:integer}
In this section the color algebra is commutative and we work over
$\C$. Here $M^*$ denotes the conjugate transpose and
$\norm{M}_F^2=\tr(M^*M)$. The color matrices are commuting normal matrices. Their joint
eigenspaces give the primitive orthogonal projections $E_i$ in the
algebra, with $E_0=J/n$. Their number is $s$ by simultaneous
diagonalization, and their ranks $m_i$ are the multiplicities.
In particular $\sum_{i\ne0}m_i=n-1=k(s-1)$.

\begin{proposition}\label{prop:arithmetic}
Suppose that in a commutative equivalenced scheme the entries of
$nE_i$ are algebraic integers for each $i\ne0$. Then the scheme is
pseudocyclic. In particular it suffices that its Krein parameters be
algebraic integers.
\end{proposition}
\begin{proof}
Write $E_i(t)$ for the value on color $t$. The diagonal equals $m_i/n$.
For $i\ne0$ the row sums vanish, giving
\[
                  m_i/k=-\sum_{t\ne0}n E_i(t).
\]
A rational algebraic integer is integral. Thus $k\mid m_i$, and since
the nonprincipal ranks average $k$, all are $k$.

The Krein parameters are the structure constants in the primitive
basis for the scaled entrywise product $(U,V)\mapsto nU\circ V$.
Multiplication by $E_i$ for this product has eigenvalues $n E_i(t)$
on the color basis. If the structure constants are algebraic integers,
so are these eigenvalues by the characteristic polynomial and
transitivity of integrality.
\end{proof}

For instance, if the scheme has a dual whose intersection numbers
are its Krein parameters, the sufficient condition is automatic.
This includes translation schemes on finite abelian groups
\cite[\S6]{MT}. Below we need only the entry condition on a quotient.

\subsection{Matchings and internal multiplicities}\label{sec:inside}
Choose a proper equivalence with $q>1$ blocks of size $b>1$ and
averaging matrix $F$. Each internal color restricts to every block.
Products of internal colors use only internal colors and the same
intersection numbers on all blocks. Thus the blocks have a common
internal table. We will realize each internal color as the displacement
of an automorphism on a copy of one block.

By Lemma~\ref{lem:blocks}, an external color meets each rectangle
$C\times D$ between blocks in a partial matching. Since $B_iF=FB_i$,
all row and column sums in that rectangle are equal. A nonempty
matching is therefore perfect. The supports of the matrices $b B_i F$
for external $i$ define quotient colors on ordered pairs of distinct
blocks. Each support is a union of whole rectangles and also a union of
original colors. If two supports meet, each of the two colors occurs in
a common rectangle, hence is contained in the other's support.
Taking whole rectangles then gives equal supports. The quotient colors
have valency $k$. Their matrices and the identity span the restriction
of the algebra to block-constant vectors, where an internal matrix
acts by its valency and an external one by its quotient color matrix.
This proves that the quotient is an equivalenced scheme of rank
$1+(q-1)/k$. More precisely, the isometry $T e_C=\one_C/\sqrt b$ has
$TT^*=F$. The map $A\mapsto T^*AT$ identifies $\al F$ with the
quotient algebra, with inverse $G\mapsto TGT^*$.

Fix a quotient color $S$ off the diagonal. There are exactly $b$
original colors over it, since their matchings partition a rectangle
of size $b^2$. For distinct such labels $i,j$ the internal part of
$B_i^* B_j$ has row sum $k$. Each of the $k$ incoming $i$-neighbors
gives exactly one outgoing $j$-edge back to the original block.
There are no diagonal entries. The internal part is thus one internal
color with coefficient one, since each nontrivial internal color
has valency $k$. The internal part of $B_i B_j^*$ is its transpose
by commutativity.

In a fixed rectangle $C\times D$ of $S$, the labels form a Latin square.
Color a pair of different symbols $i,j$ by the internal color just
found in $B_i^* B_j$ and equal symbols by the diagonal. Every row,
as a map from $D$ to the symbols, preserves colors. Every column
from $C$ to the symbols reverses colors, by the transpose identity.
Compose the inverse of one row with a second row, going from symbols
to $D$ and back. The resulting permutation preserves colors and takes
every symbol to another at one fixed color, the reverse of the color
between the row indices. All internal colors arise as we vary the rows.

Let $E$ be an internal primitive projection on this symbol scheme.
For each displacement color $t$, take the permutation matrix $G$
sending the basis vector of a symbol to that of its image. Then
$\tr(GE)=bE(t)$. This trace is an algebraic integer, since $G$ commutes
with $E$ and its restriction to the range of $E$ has finite order.
Proposition~\ref{prop:arithmetic} on the symbol scheme gives rank $k$
for every nonprincipal internal projection. The same holds on all
blocks, since their identified algebras have the same ordinary trace
on the color basis.

\subsection{Recovering the quotient entries}\label{sec:quotient}
The quotient accounts for the primitive projections under $F$. To
show that their nonprincipal ranks are $k$, we first determine the
ranks under $I-F$. The equality case will make each rectangle of
a projection under $I-F$ have the same Frobenius norm.

There are $(n-q)/k$ primitive projections under $I-F$, with total
rank $n-q$. Each nonprincipal internal projection lifts block diagonally
to a projection $P$ of rank $kq$ in the full algebra, by using its
coefficients on the internal colors. These lifts are orthogonal and
sum to $I-F$. Every primitive projection $E_i$ under $I-F$ therefore
lies under exactly one such $P$. The rectangle $E_i[C,C]$ belongs to
the internal algebra and is supported under the primitive projection
$P[C,C]$. It is a scalar multiple of $P[C,C]$, and the scalar is
positive by the constant positive diagonal of $E_i$. Hence $m_i\ge k$.
Averaging forces $m_i=k$ for every index under $I-F$.

Fix one lift $P$, which exists since $b>1$. Exactly $q$ primitive
projections lie under it. For each of these,
$E_i[C,C]=P[C,C]/q$ by the trace. Factoring $E_i$ as a matrix with
$k$ orthonormal columns times its adjoint and restricting the rows
to each block gives
\begin{equation}\label{eq:isometry}
 E_i[C,D]=q^{-1}U_{i,C}U_{i,D}^*,\qquad
 \norm{E_i[C,D]}_F^2=k/q^2,
\end{equation}
where $U_{i,C}$ is an isometry from $\C^k$ onto the range of $P[C,C]$.

Write $F_j$ for the primitive projections under $F$ and $d_j$ for their
ranks. If $G_j$ denotes the corresponding quotient projection on the
$q$ blocks, then $F_j$ is constant with value $G_j(C,D)/b$ on
$C\times D$, by using normalized block indicators. For the $q$ indices
under the fixed $P$ write
\[
                   n F_j\circ E_i=\sum_l R_j(i,l) E_l .
\]
This stays under $P$ because the product scales each rectangle by a
scalar and $P$ is block diagonal. All coefficients are nonnegative by
the Schur product theorem. Also $\sum_j R_j=J$ since
$nF\circ E_i=P$ by the diagonal blocks. Taking traces gives
$\sum_l R_j(i,l)=d_j$. On the other hand, orthogonality and
\eqref{eq:isometry} give, for each $i$,
\[
 k\sum_l R_j(i,l)^2
    =\norm{nF_j\circ E_i}_F^2
    =\sum_{C,D}|qG_j(C,D)|^2\,k/q^2
    =k d_j .
\]
Each entry is between zero and one. Equality of the sum and sum of
squares on each row forces every entry to be zero or one.

Finally, restriction to any fixed rectangle gives
\[
 \sum_l R_j(i,l)E_l[C,D]=qG_j(C,D) E_i[C,D].
\]
Some coordinate of this list of matrices gives a nonzero vector by
\eqref{eq:isometry}. Thus each $qG_j(C,D)$ is an eigenvalue of the
integer matrix $R_j$. Proposition~\ref{prop:arithmetic} applied to the
quotient gives $d_j=k$ for every nonprincipal quotient index. Together
with the ranks under $I-F$, this proves Theorem~\ref{thm:blocks}.
\hfill$\square$

\section{Consequences for graphs and for the degree}\label{sec:consequences}

\subsection{What pair refinement detects}\label{sec:graphs}

For a finite simple graph, start with the colors equality, adjacency
and distinct nonadjacency. In each round 2-WL retains the old color of
$(x,z)$ and records the multiset
\[
             \big\{\!\big\{(r(x,y),r(y,z)):y\in\Omega\big\}\!\big\}.
\]
At stability the multiplicities are the intersection numbers. Reversal
takes colors to colors by induction on the rounds. To compare graphs
use common color names, counting intermediate vertices within each
graph. Run until the partition of the combined collection of pairs
stabilizes. We say that 2-WL \emph{identifies} a graph if it distinguishes
it from every nonisomorphic graph by the color multiplicities.

Every automorphism preserves the stable colors. The converse question
is whether equal colors witness the existence of automorphisms.
A second question asks whether matching color multiplicities across
graphs guarantee an isomorphism. The first is about schurity, the second about
separability~\cite[Theorem~2.1]{FKV}.

\begin{corollary}\label{cor:graphs}
Let the stable 2-WL coloring of an $n$-vertex graph $X$ have one
diagonal color and common off-diagonal valency $k$. Under either size
hypothesis of Theorem~\ref{thm:main}, 2-WL identifies $X$, and its stable
colors are the orbits of $\operatorname{Aut}(X)$ on ordered pairs.
If 2-WL does not distinguish $X$ from $Y$, there are exactly $nk$
isomorphisms $X\to Y$, listable in deterministic polynomial time.
Any assignment of an ordered pair of distinct vertices to a pair of the
same stable color extends uniquely.
\end{corollary}
\begin{proof}
Isomorphisms preserve each round, and the final colors record adjacency.
When multiplicities match, the common color names identify the
intersection tables since another round cannot separate occurrences
of the same color. Apply Theorem~\ref{thm:main}. The free transitive
action of $\operatorname{Aut}(Y)$ on each off-diagonal color gives unique
extension. Refinement takes polynomial time.
\end{proof}

On an odd cycle of length $n\ge5$ the stable colors are the cyclic
distances. Dihedral symmetries prevent finer distinctions, and the
color algebra detects distance via powers of the adjacency matrix.
Here $k=2$. Distinct vertices $x,z$ have a unique agreement witness,
the solution of $2y=x+z$ modulo $n$. Prescribing the image of $x$ and
either allowed image of $z$ determines a rotation or reflection.
General graphs can have several diagonal colors.

\subsection{Which degrees can occur?}\label{sec:orders}

Counting a row gives $n\equiv1\pmod k$. Hirasaka, Kyoung-Tark Kim and
Park~\cite[p.~219]{HKiP} deduced a stronger criterion for $k=3$ via
Boykett's theorem on Ferrero pairs~\cite[Theorem~1]{Boykett}.
Moon~\cite[Remark~4.8]{Moon} made the connection for $k=4$.

\begin{corollary}\label{cor:orders}
Let $k>1$ and suppose $n,k$ satisfy either size hypothesis of
Theorem~\ref{thm:main}. An equivalenced scheme of degree $n$ and
valency $k$ exists if and only if
\[
                 k\mid p^a-1\qquad\text{for every }p^a\parallel n,
\]
where $a\ge1$ is the exact exponent of the prime $p$ in $n$.
Sufficiency holds for every $n>1$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:main} the group $G$ of color-preserving
automorphisms is Frobenius of order $nk$. We recall the divisibility
argument. By the Frobenius kernel theorem, the identity and the
fixed-point-free elements form a regular normal subgroup $K$ of
order $n$. For a Sylow $p$-subgroup $P$ of $K$, conjugacy of Sylow
subgroups in $K$ gives $G=K N_G(P)$, so $[N_G(P):N_K(P)]=k$.
If $1\ne x\in P$, then $C_G(x)\subseteq K$. Indeed, an element
outside $K$ has a unique fixed point, which $x$ would have to fix
if the two commuted. Thus the stabilizer of $x$ under conjugation
by $N_G(P)$ lies in $N_K(P)$. Every orbit on $P\setminus\{1\}$ has
size divisible by $k$, giving $k\mid |P|-1=p^a-1$.

Conversely, take the additive group of the product of the fields
$\mathbb F_{p^a}$ over the exact prime powers in $n$. Choose a scalar
of order $k$ in each field. Simultaneous multiplication by these
scalars generates a cyclic group of order $k$ acting freely on the
nonzero elements. Adjoin all translations. The orbits of the resulting
group on ordered pairs give a scheme of the required valency.
\end{proof}

For $k=5$, $11^a$ works for $a\ge1$, but large $n=20t+6$ fail at
$2\parallel n$ despite the row count.

For $k=3$ and sufficiently large primes $n\equiv1\pmod3$, a scheme
exists but no simple graph has such a stable coloring. Indeed, by
Corollary~\ref{cor:graphs} and Theorem~\ref{thm:main} its automorphism
group would be Frobenius with a cyclic kernel of order $n$. Label the
vertices modulo $n$ so the kernel acts by translations. Adjacency
then depends only on the difference up to sign. Thus negation would
be an automorphism of order two fixing zero, yet the stabilizer
has order three.

\begin{corollary}\label{cor:density}
For each fixed $k>2$, the degrees admitting an equivalenced scheme of
valency $k$ have natural density zero even among $n\equiv1\pmod k$.
For $k=2$ every odd degree greater than one occurs.
\end{corollary}
\begin{proof}
For $k>2$ and large $n$, Corollary~\ref{cor:orders} requires every prime
$p\equiv-1\pmod k$ to occur to an even exponent. For a finite set $S$
of these primes, exclude integers divisible exactly once by some
$p\in S$. The limiting fraction left in $n\equiv1\pmod k$ is
\[
                  \prod_{p\in S}(1-1/p+1/p^2)
\]
by the Chinese remainder theorem modulo $k$ and the $p^2$.
The sum of reciprocals of the primes in this class diverges by
Dirichlet's theorem in density form~\cite[Theorem~4.11]{Kedlaya}.
Thus the product can be made arbitrarily small. For $k=2$ use the
construction in Corollary~\ref{cor:orders}.
\end{proof}

\Needspace{10\baselineskip}
\small
\raggedright
\phantomsection
\pdfbookmark[1]{References}{bibtoc}
\bibliographystyle{linkedtitles}
\bibliography{references}
\end{document}